\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm,top=19mm,bottom=20mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,tgheros}
\usepackage[table]{xcolor}
\usepackage{booktabs,microtype}
\usepackage{hyperref}
\pdftrailerid{}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\definecolor{ink}{HTML}{142C41}
\definecolor{accent}{HTML}{006760}
\definecolor{muted}{HTML}{476378}
\definecolor{pale}{HTML}{EDF4F5}
\definecolor{cell0}{HTML}{215387}
\definecolor{cell1}{HTML}{FF896C}
\definecolor{cell2}{HTML}{54C9B2}
\definecolor{cell3}{HTML}{794A93}
\definecolor{cell4}{HTML}{FFD158}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
  pdftitle={A Rectangle-Free Five-Colouring of the 26 \texttimes{} 26 Grid},
  pdfauthor={Jason Davies},
  pdfsubject={A five-colouring of the 26 by 26 grid with no monochromatic rectangle},
  pdfkeywords={bipartite Ramsey numbers, grid colouring, four-cycle, cyclic shift},
  pdflang=en-GB}
\newcommand{\heading}[1]{\par\vspace{4pt}{\color{accent}\sffamily\bfseries\large #1}\par}
\newcommand{\folio}[1]{%
  {\small\sffamily\color{accent}\textls[85]{#1}\hfill \thepage\,/\,3}\par
  \vspace{-6pt}\textcolor{accent}{\rule{\linewidth}{.6pt}}\par}
\newcommand{\titleline}[1]{{\sffamily\bfseries\fontsize{19}{23}\selectfont #1\par}}
\newcommand{\caplabel}[1]{{\sffamily\bfseries\color{accent}#1.}\enspace}
\title{A Rectangle-Free Five-Colouring of the 26\,\texttimes\,26 Grid}
\author{Jason Davies}
\date{12 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  {\sffamily\bfseries\fontsize{18.5}{23}\selectfont\@title\par}
  {\sffamily\textbf{\@author}\quad
    \small\href{mailto:jason@jasondavies.com}{jason@jasondavies.com}%
    \hfill\textcolor{muted}{\@date}\par}\vspace{2pt}}
\makeatother
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace}{\par}
\newcommand{\tile}[2]{\begingroup\setlength{\fboxsep}{0pt}%
  \colorbox{cell#1}{\makebox[#2][c]{%
    \ifnum#1=0\color{white}\else\ifnum#1=3\color{white}\else\color{ink}\fi\fi
    \rule[-\dimexpr(#2-\ht\strutbox+\dp\strutbox)/2\relax]{0pt}{#2}%
    \sffamily #1}}\endgroup}
\newcommand{\key}[2]{{\sffamily\small\bfseries\tile{#1}{15pt}}\hspace{5pt}#2 cells}
\newlength{\side}
\newcommand{\gapafter}[1]{\ifnum#1=26 0pt\else
    \ifnum\numexpr#1/4*4\relax=#1 3.4pt\else .75pt\fi\fi}
\newcount\gridx
\newcount\gridy
\newcommand{\axisnum}[1]{\makebox[\side][c]{%
    \color{muted}\sffamily\scriptsize\number#1}}
\def\gridcell#1{\ifx#1X\let\next\relax\else
  \tile{#1}{\side}\advance\gridx by 1\hskip\gapafter{\gridx}%
  \let\next\gridcell\fi\next}
\newcommand{\gridrow}[1]{%
  \hbox{\axisnum{\gridy}\kern1.5pt\gridx=0\gridcell#1X}%
  \advance\gridy by 1\vskip\gapafter{\gridy}}
\newcommand{\fullgrid}{\begingroup\footnotesize
  \vbox{\offinterlineskip\hbox{\hskip\side\kern1.5pt\gridx=0
    \loop\axisnum{\gridx}\advance\gridx by 1\hskip\gapafter{\gridx}%
    \ifnum\gridx<26\repeat}\kern4pt
    \gridy=0
    \gridrow{34412413143102210243002304}
    \gridrow{13443241114310223024300240}
    \gridrow{41341324311421024302230004}
    \gridrow{44134132431122102430023040}
    \gridrow{41320233024332110042144031}
    \gridrow{24133023302413212004014413}
    \gridrow{32413302430211324200401431}
    \gridrow{13242330243021130420440113}
    \gridrow{11230144400204231342321330}
    \gridrow{31124014240030422134332103}
    \gridrow{23114401024023044213133230}
    \gridrow{12311440002442303421213303}
    \gridrow{02432114013300342402134212}
    \gridrow{30244211301340032240213421}
    \gridrow{43021421330134000224421312}
    \gridrow{24301142133003404022342121}
    \gridrow{02210320421343041134042314}
    \gridrow{10220032342144304113304241}
    \gridrow{21022003134204433411230414}
    \gridrow{22103200213430441341423041}
    \gridrow{00434302221434213013241102}
    \gridrow{30042430422113423301124120}
    \gridrow{43000243142221341330112402}
    \gridrow{04303024214242130133411220}
    \gridrow{20201414030312121313040442}
    \gridrow{02024141303021213131404024}
  }\endgroup}
\newcommand{\sample}[1]{\hbox{\gridx=0\expandafter\gridcell#1X}\kern.5pt}

\def\countcell#1{\ifx#1X\let\next\relax\else
  \ifcase#1\def\shade{pale}\color{muted}\or
    \edef\shade{cell\shadeindex!38}\color{ink}\or
    \edef\shade{cell\shadeindex}\color{ink}%
    \ifnum\shadeindex=0\color{white}\fi\ifnum\shadeindex=3\color{white}\fi
  \fi
  \colorbox{\shade}{\makebox[12.4pt]{\rule[-3pt]{0pt}{12.4pt}#1}}%
  \kern.7pt\let\next\countcell\fi\next}
\newcommand{\countrow}[1]{\hbox{\countcell#1X}\kern.7pt}
\newcommand{\pattern}[7]{\begin{minipage}[c]{.17\linewidth}\centering
    $A_{#1}$\par\vspace{4pt}
    \sffamily\footnotesize\def\shadeindex{#1}\setlength{\fboxsep}{0pt}%
    \vbox{\offinterlineskip
      \countrow{#2}\countrow{#3}\countrow{#4}%
      \countrow{#5}\countrow{#6}\countrow{#7}}%
  \end{minipage}}

\begin{document}
\color{ink}
\pdfbookmark[1]{The colouring}{grid}
\folio{BIPARTITE RAMSEY NUMBERS}
\maketitle
\begin{abstract}
We give an explicit five-colouring of the $26\times26$ grid with no monochromatic rectangle.
A symmetry of order four encodes the 676 cells in 170 digits and reduces the verification
to 85 pairs of rows. This gives $b_5(2)\ge27$ for the five-colour bipartite Ramsey number of $C_4$.
\end{abstract}

\vfill
\noindent\makebox[\linewidth][c]{\fullgrid\hspace*{16.6pt}}\par
\vspace{4pt}
{\sffamily\small\hspace*{16pt}\key{0}{132}\hfill\key{1}{132}\hfill%
\key{2}{138}\hfill\key{3}{136}\hfill\key{4}{138}\hspace*{16pt}\par}
\vspace{3pt}
{\small\caplabel{Figure 1}The wider gaps divide each axis into six groups of four and one group of two.
Within a block, moving down one row shifts the colours one place to the right, with wraparound.\par}

\vfill
\heading{The Ramsey bound}
Let $b_5(2)$ be the least $n$ for which every five-colouring of the edges of $K_{n,n}$
contains a monochromatic $C_4$. Taking rows and columns as vertices and cells as edges
identifies rectangles with four-cycles. The finite-field construction in~\cite{fggp}
gives a rectangle-free five-colouring of the $25\times30$ grid. Figure~1 answers the
$26\times26$ question of Liu, Chew and Heule~\cite{liu}. It sharpens the bounds
\mbox{$26\le b_5(2)\le28$} of~\cite{ddr} to $\boldsymbol{b_5(2)\in\{27,28\}}$.

\newpage
\pdfbookmark[1]{Construction and proof}{proof}
\folio{THE COLOURING}
\titleline{Construction and proof}
\textbf{Theorem.} There is a five-colouring of a $26\times26$ grid in which no two
distinct rows and two distinct columns meet in four cells of the same colour.

\emph{Proof.} On each axis take groups of sizes $(n_0,\ldots,n_6)=(4,4,4,4,4,4,2)$.
Write $(i,x)$ for row $x$ of group $i$ and $(j,y)$ for column $y$ of group $j$.
Let $W_{ij}$ be the word in position $(i,j)$ of the table below. With all indices starting at zero, set
\[
 F\big((i,x),(j,y)\big)= W_{ij}\big[(y-x)\bmod\gcd(n_i,n_j)\big].
\]
\noindent\begin{minipage}[c]{.66\linewidth}\centering
\renewcommand{\arraystretch}{1.14}\setlength{\tabcolsep}{8.5pt}
\rowcolors{2}{pale}{white}
\begin{tabular}{cccccccc}
\toprule
$i\backslash j$ & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
0 & 3441 & 2413 & 1431 & 0221 & 0243 & 0023 & 04\\
1 & 4132 & 0233 & 0243 & 3211 & 0042 & 1440 & 31\\
2 & 1123 & 0144 & 4002 & 0423 & 1342 & 3213 & 30\\
3 & 0243 & 2114 & 0133 & 0034 & 2402 & 1342 & 12\\
4 & 0221 & 0320 & 4213 & 4304 & 1134 & 0423 & 14\\
5 & 0043 & 4302 & 2214 & 3421 & 3013 & 2411 & 02\\
6 & 20 & 14 & 03 & 12 & 13 & 04 & 42\\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.305\linewidth}\centering\small
\setlength{\side}{17pt}
\makebox[.53\linewidth]{$W_{00}=3441$}\hspace{7pt}%
\makebox[.36\linewidth]{$W_{06}=04$}\par\vspace{4pt}
\makebox[.53\linewidth]{\vbox{\offinterlineskip
\sample{3441}\sample{1344}\sample{4134}\sample{4413}}}\hspace{7pt}%
\makebox[.36\linewidth]{\vbox{\offinterlineskip
\sample{04}\sample{40}\sample{04}\sample{40}}}\par\vspace{3pt}
\color{muted}The first and last blocks in the top group of rows.
\end{minipage}

\vspace{4pt}
Advance each position by one within its group, wrapping around at the end.
Doing this on both axes preserves $y-x$ modulo $\gcd(n_i,n_j)$, and hence the colour.
This permutation has order four. The $36\cdot4+13\cdot2=170$ digits specify all 676 cells.

\heading{Which row pairs need checking?}
Two rows \emph{agree in colour $k$} at a column if both entries there are $k$.
Rows 0 and 1, for instance, agree at columns $2,8,14,21$ in colours $4,1,2,0$,
respectively. A monochromatic rectangle occurs exactly when some pair agrees
in the same colour at least twice.

The shift preserves agreement counts because it permutes the columns. For rows
in different groups, shift the earlier row to the start of its group and take each
possible row of the later group. This gives $4\binom62+2\cdot6=72$ orbits of size four.
Within each group of four, adjacent pairs form one orbit of size four and opposite
pairs one of size two. The last two rows give a single fixed pair. Thus there are
$78+6+1=85$ orbits covering all $78\cdot4+6\cdot2+1=325$ pairs.

\heading{Counting agreements in two ways}
For one pair per orbit, mark each colour in which the rows agree at least once in
Figure~1. Let $N_k$ be the sum of the sizes of the orbits marked $k$.
A column $c$ with $d_c(k)$ entries of colour $k$ contributes
$\binom{d_c(k)}2$ agreements, counting a pair each time it agrees.
\begin{center}
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.05}\small
\begin{tabular}{lccccc}
\toprule
Colour $k$ & 0 & 1 & 2 & 3 & 4\\
\midrule
Marked orbits of size four & 66 & 66 & 74 & 72 & 74\\
Marked orbits of size two & 3 & 3 & 2 & 2 & 2\\
Marked orbits of size one & 0 & 0 & 0 & 0 & 0\\
Distinct pairs $N_k$ & 270 & 270 & 300 & 292 & 300\\
\midrule
Columns with $d_c(k)=4,5,6$ & $(0,24,2)$ & $(0,24,2)$ & $(0,18,8)$ & $(2,16,8)$ & $(0,18,8)$\\
Total agreements $\sum_c\binom{d_c(k)}2$ & 270 & 270 & 300 & 292 & 300\\
\bottomrule
\end{tabular}
\end{center}
For example, $N_3=4\cdot72+2\cdot2=292=2\cdot6+16\cdot10+8\cdot15$.
In each colour the total equals the number of distinct pairs, so no pair agrees
twice in the same colour.\hfill$\square$

\newpage
\pdfbookmark[1]{How the colouring was found}{search}
\setlength{\parskip}{4pt}
\folio{THE SEARCH}
\titleline{How the colouring was found}
Following Liu, Chew and Heule~\cite{liu}, we used cyclic shifts on a $24\times24$ interior.
For $0\le i,j<6$ let $A_k(i,j)$ count the occurrences of $k$ in $W_{ij}$. Each occurrence
gives four cells, one in each row and column of the block.

\vspace{3pt}
\pattern{0}{000112}{011021}{012100}{101210}{120101}{210010}\hfill%
\pattern{1}{112100}{100201}{210011}{021001}{101020}{001112}\hfill%
\pattern{2}{010211}{111110}{101111}{110021}{211001}{012101}\hfill%
\pattern{3}{111011}{121100}{100112}{102101}{011111}{110120}\hfill%
\pattern{4}{211010}{101012}{021110}{110111}{001211}{111101}\par
\vspace{2pt}
{\small\caplabel{Figure 2}The five counts sum to four in each block. For $3441$ they are $(0,1,0,1,2)$.\par}

We use Propositions~6--8 of the extended version of~\cite{liu}. Opposite offsets of
colour $k$ would form a rectangle with rows and columns two apart. Thus $k$
occurs at most twice per word, and a double uses adjacent offsets modulo four.
Each double makes the first two rows of its block agree in colour $k$, so each
row of $A_k$ has at most one double. The same holds for columns.

Two distinct rows of $A_k$ have dot product at most four. Fix one grid row in the
first group and compare it with all four rows of the second group. In a block
column with counts $a,b$, its $a$ cells of colour $k$ each match $b$ rows, giving
$ab$ agreements. Each pair contributes at most one in colour $k$.
\heading{Making room for the border}
Rows receiving colour $k$ in a new column must have disjoint sets of $k$-coloured
positions in the interior. At most four sets of size five fit in 24 columns, or six
sets of size four.

In Figure~2 every row and column of $A_2,A_3,A_4$ sums to five. For $A_0,A_1$
the sums on each axis are $4,4,4,5,5,5$ in some order. On each new line the five
upper bounds sum to $3\cdot4+2\cdot6=24$, so each must be attained outside the
$2\times2$ corner. In particular, the six rows receiving colour~0 in a new column
must each have four zeros in the interior. Their sets of zeros partition the 24 columns.

The search matched five matrices summing to four in every block. We solved
for the parities of the offsets first, then for their remaining bits. We filled the
border using disjoint sets as above and checked the corner. The resulting border
respects the shift if we swap the last two rows and the last two columns.
\heading{Why this grid stops at 26}
Any new row needs some colour in at least six columns. The sets of rows carrying
that colour in those columns must be disjoint. By the table on page~2, they
need at least $4+4+4\cdot5=28$ rows. The same counts hold for rows, ruling out
a new column too. This leaves the general $27\times27$ question undecided.

\vfill
{\small\textbf{Verification and provenance.} The Lean~4 kernel checked all 1,625 choices of a row pair
and a colour. \mbox{GPT-6.3-Astra} helped design and run the search, wrote the Lean proof
and drafted this note. The colouring, verification scripts, Lean formalisation and
search code are available in the
\href{https://github.com/jasondavies/rectangle-free-26x26}{\mbox{companion GitHub repository}}.\par}

\begingroup\small\raggedright
\setlength{\parskip}{2pt}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{4pt}{2pt}%
  {\sffamily\bfseries\large\color{accent}}}
\makeatother

\endgroup
\end{document}